\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\1}{\mathbf 1}
\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Total variation and concentration of Gaussian quadratics]{Total variation under translation and sharp concentration for Gaussian quadratic polynomials}
\hypersetup{pdftitle={Total variation under translation and sharp concentration for Gaussian quadratic polynomials},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We determine the L\'evy concentration function of an arbitrary real Gaussian quadratic polynomial up to universal factors, uniformly over the window length. A three-term formula uses the two largest individual scales and the variance of the remainder. The terms describe ordinary concentration, a square-root singularity and a logarithmic enhancement that requires opposite signs. Noncentrality enters the singular terms through explicit exponential factors. We give the leading constant at an isolated saddle and deduce the sharp modulus of Kolmogorov distance under a Wasserstein error budget. We prove that the total variation distance to a translate is comparable to the largest mass of an interval of the translation length, uniformly in all coefficients. This also determines the worst effect of independent additive noise under a first moment constraint.
\end{abstract}
\maketitle

\section{Three scales}

Let $Z_i$ be independent standard real Gaussians and put
\[
 X=\sum_i Y_i,\qquad
 Y_i=\lambda_i(Z_i^2-1)+\mu_i Z_i.\]
Write $Q_X(h)=\sup_x\PP(x<X\le x+h)$ for $h>0$. We assume $\sum_i(\lambda_i^2+\mu_i^2)<\infty$. Diagonalization after whitening reduces every finite-dimensional Gaussian quadratic to this form up to translation. Retain the pure linear terms. For $\lambda_i\ne0$ set
\[
 a_i=\frac{|\mu_i|}{2|\lambda_i|},\quad
 s_i=|\lambda_i|(1+a_i),\quad
 w_i=\frac{e^{-a_i^2/2}}{\sqrt{|\lambda_i|}} .
\]
For $\lambda_i=0$ put $s_i=|\mu_i|$ and $w_i=0$. Reorder by decreasing $s_i$ and pad finite lists with zeros. Set
$\tau_j=(\sum_{i\ge j}s_i^2)^{1/2}$. The notation $\asymp$ denotes upper and lower bounds by universal positive factors.

\begin{theorem}\label{main}
Uniformly over all coefficients and $h>0$,
\begin{equation}\label{profile}
 \frac{Q_X(h)}h\asymp
 \frac1{h+\tau_1}
 +\frac{w_1\sqrt{s_1}}{\sqrt{(h+\tau_1)(h+\tau_2)}}
 +\1_{\{\lambda_1\lambda_2<0\}}w_1w_2
              \log\left(1+\frac{s_2}{h+\tau_3}\right).
\end{equation}
Any ordering among ties works.
\end{theorem}

Computing the profile requires only the top two scales and an accumulated sum of squares. For one dominant noncentral square the singular term overtakes the ordinary term around $h+\tau_2\asymp s_1^2 w_1^2$, which may be exponentially small. If the two leading terms have opposite signs, all the smaller terms together regularize the logarithm at scale $\tau_3$.

For positive coefficients, bounds on the maximal density were obtained by Bobkov, Naumov and Ulyanov \cite{BNU}. Choudhary and Kuchibhotla \cite{CK} bound the concentration function for signed, noncentral series by characteristic function estimates and study the transition between degenerate and nondegenerate statistics. A bound using the absolute characteristic function alone has identical inputs for $Z_1^2+Z_2^2$ and $Z_1^2-Z_2^2$. Their concentration functions differ by an unbounded factor. In \eqref{profile} the two signs matter only in one term, and all three contributions have matching lower estimates.

\section{Single variables and diffuse remainders}

Write $U\lesssim V$ when $U\le C V$ with an absolute constant $C$. We have $\Var Y_i\asymp s_i^2$ and $w_i\sqrt{s_i}\lesssim1$. For a nonzero quadratic coefficient suppress the index, put $l=|\lambda|$, $b=l/(1+a)^2$, and translate and reflect the variable to $l(Z+a)^2$.

\begin{lemma}\label{split}
The density $f$ of this square admits a decomposition $f=g+v$ into nonnegative subdensities satisfying
\[
 \|g\|_\infty\lesssim1/s,\qquad
 v(y)\asymp w y^{-1/2}\1_{\{0<y<b\}}.
\]
In addition,
\begin{equation}\label{logabsorb}
 w\sqrt{s}\,[1+\log(s/b)]\lesssim1,\qquad
 \frac{ws}{\sqrt b}\lesssim1.
\end{equation}
For a pure nonzero linear term take $v=0$.
\end{lemma}
\begin{proof}
For $z=\sqrt{y/l}$ the density is
\[
 f(y)=\frac{e^{-(z-a)^2/2}+e^{-(z+a)^2/2}}{2\sqrt{2\pi}\,l z}.
\]
Take $v=f\1_{(0,b)}$. There $z\le1$ and $az\le1$. For $z\ge1/(1+a)$ and $z\ge a/2$ the denominator is at least a constant times $s$. On the remaining range use $(1+a)^2 e^{-a^2/8}\lesssim1$. Both bounds in \eqref{logabsorb} follow since $s/b=(1+a)^3$.
\end{proof}

\begin{lemma}\label{diffuse}
Let $U$ be a sum over a sublist with $r^2=\sum s_i^2>0$. Then
$Q_U(h)\lesssim\min\{1,\sqrt{h/r}\}$.
If the sublist can be split into two groups each of scale at least $r/3$, then for $0<h\le r$,
\[
 Q_U(h)\lesssim (h/r)\log(er/h).
\]
\end{lemma}
\begin{proof}
Direct Gaussian integration gives
\[
 |\E e^{itY_i}|^4
 =\frac1{1+4\lambda_i^2t^2}
   \exp\left(\frac{-2\mu_i^2t^2}{1+4\lambda_i^2t^2}\right)
 \le(1+s_i^2t^2)^{-1},
\]
by $e^x\ge1+x$. Multiplication yields $(1+r^2t^2)^{-1/4}$ for the modulus of the characteristic function of $U$, or $(1+r^2t^2/9)^{-1/2}$ by splitting. The estimates follow by integrating on $|t|\le1/h$ and multiplying by $Ch$. Indeed $(\sin(u/2)/(u/2))^2$ is bounded below for $|u|\le1$ and is the Fourier transform of the triangular density supported on $[-1,1]$. For an infinite series the characteristic functions converge by $L^2$ convergence.
\end{proof}

\section{Upper estimates}

Write $r=\tau_2$. If $h\ge\tau_1$, the ordinary term suffices. If $s_1$ is small compared with $r$, one needs a density estimate of order $1/r$ rather than $1/s_1$. More precisely, if $s_1\le r/2$, greedily collect squared scales until they first reach $\tau_1^2/5$, twice in succession. Each resulting block has mass at most $2\tau_1^2/5$ and a third block remains with mass at least $\tau_1^2/5$. The characteristic function is bounded by $(1+\tau_1^2t^2/5)^{-3/4}$, which is integrable with integral $O(1/\tau_1)$.

Now $s_1>r/2$ and $h<\tau_1$. Thus $h+\tau_1\asymp s_1$ and the second term of \eqref{profile} is comparable to $w_1/\sqrt{h+r}$. The bounded part of the first density contributes at most $Ch/s_1$. For the singular part we need only bound the concentration after convolution with $v_1$. If $h\ge r$, integrating the singular density directly gives $Cw_1\sqrt h$. Suppose $h<r$. When $s_2\le\tau_3$ the remainder from index two can be split as in Lemma~\ref{diffuse} by accumulating squared scales to $r^2/4$ with overshoot at most $r^2/2$. To see the gain, let $U$ be this remainder and take the singularity at zero on the right. On $0<y\le h$ its contribution to an interval of length $h$ is bounded by
$Cw_1\sqrt h\,Q_U(h)$. On $L<y\le2L$, $L=2^j h$, $j\ge0$, it is at most
\[
 Cw_1 h L^{-1/2} Q_U(2L).
\]
Indeed for each value of $U$ at most length $h$ is integrated, and the permitted values of $U$ lie in an interval of length at most $2L$. Summing using Lemma~\ref{diffuse} below $r$ and the bound one above $r$ gives $Cw_1h/\sqrt r$. Reflection gives the same result.

It remains to treat $s_2>\tau_3$, so $s_2\asymp r$. The convolution of $v_1$ with $g_2$ is bounded by $Cw_1/\sqrt{s_2}$ by integrating up to $s_2$ using the density bound and above $s_2$ using the mass bound. For the convolution of both singular terms with equal signs the beta integral gives a bound $\pi Cw_1w_2\lesssim w_1/\sqrt{s_2}$. For opposite signs translate the two endpoints to zero. The density at $x\ne0$ is bounded by
\[
 Cw_1w_2\int_0^{s_2}\frac{dy}{\sqrt{y(y+|x|)}}
 \lesssim w_1w_2[1+\log_+(s_2/|x|)].
\]
Here the smaller of the two nonnegative integration coordinates never exceeds $b_2\le s_2$.

Average the logarithm over an independent uniform interval of length $h$ and the remaining sum from index three. Their signed sum $W$ satisfies
$\sup_x\PP(|W-x|\le u)\lesssim\min\{1,\sqrt{u/(h+\tau_3)}\}$ by either the uniform density or Lemma~\ref{diffuse}. Integration of this bound against $du/u$ from $0$ to $s_2$ gives at most
$C+\log_+(s_2/(h+\tau_3))$. Multiplying back by $h$ and absorbing the constant gives the upper half of \eqref{profile}.

\section{Matching windows}

If a sublist sums to $U$ and its independent complement has scale $r$, then for $L=h+r$,
\begin{equation}\label{pigeon}
 Q_X(h)\gtrsim (h/L)Q_U(L).
\end{equation}
Indeed the complement lies in an interval of length $CL$ with probability at least $1/2$ by Chebyshev's inequality. Cover the sum interval by $O(L/h)$ windows. Taking $U=0$ proves the ordinary lower bound. For $w_1>0$, taking $U=Y_1$ and $L=h+\tau_2\le b_1$ proves the square-root lower bound by Lemma~\ref{split}. For $w_1=0$ the second term vanishes. If $w_1>0$ and $L>b_1$, then
\[
 (h+\tau_1)w_1/\sqrt L\le w_1\sqrt L+w_1s_1/\sqrt L .
\]
When $L\le 3s_1$ this is bounded by \eqref{logabsorb}. For $L>3s_1$ the factor $\sqrt{s_1/(h+\tau_1)}$ in \eqref{profile} makes the second term at most a constant times the first.

Assume opposite signs and put $L=h+\tau_3$, $b=\min(b_1,b_2)$. If $L\ge s_2$, the logarithmic term is at most $C w_1\sqrt{s_2}/L$, absorbed by the second term when $L\le s_1$ and by the first otherwise. Suppose $L<s_2$. Then $\tau_1+h\asymp s_1$ and $\tau_2+h\asymp s_2$. In the logarithm we may replace $s_2$ by $b$ at a cost at most
\[
 w_1w_2\big[\log(s_2/b_2)+\log_+(s_2/b_1)\big].
\]
The first summand is $\lesssim w_1/\sqrt{s_2}$ by \eqref{logabsorb}. The second is $\lesssim 1/s_1$ since
$\log_+(s_2/b_1)\lesssim\sqrt{s_2/b_1}$,
$w_2\sqrt{s_2}\lesssim1$ and $w_1s_1/\sqrt{b_1}\lesssim1$.

If $b\le4L$ the remaining term is again $\lesssim w_1/\sqrt{s_2}$. Otherwise take $U=Y_1+Y_2$, translated and reflected to the difference of two positive squares. To place the difference in $(0,L]$, integrate the second square over $[L,b/2]$ and the first from the second to its value plus $L$. Lemma~\ref{split} gives probability at least $c w_1w_2 L\log(b/L)$. Equation~\eqref{pigeon} finishes the proof of Theorem~\ref{main}.

\begin{corollary}\label{saddle}
If $s_3=0$ and $\lambda_1\lambda_2<0$, then for fixed coefficients,
\[
 Q_X(h)=\frac{w_1w_2}{2\pi}\,h\log(1/h)+O_{\lambda,\mu}(h)
 \qquad(h\downarrow0).
\]
\end{corollary}
\begin{proof}
At zero each translated square density equals
$w_i y^{-1/2}/\sqrt{2\pi}+O_{\lambda,\mu}(\sqrt y)$. Subtract the leading term cut off at one. The remainder is bounded and integrable. Convolving the two leading terms with reversed orientation gives, near zero,
\[
 \frac{w_1w_2}{2\pi}\int_0^{1-|x|}
 \frac{dy}{\sqrt{y(y+|x|)}}=
 \frac{w_1w_2}{2\pi}\log(1/|x|)+O_{\lambda,\mu}(1).
\]
Away from zero the convolution is bounded. The symmetric interval maximizes the integral of the positive logarithm, giving the result.
\end{proof}

\section{Sharp transfer to distribution functions}

Write $F(h)$ for $h$ times the right side of \eqref{profile}. Let $d_K$ be Kolmogorov distance, and $W_p$ the infimum of the $L^p$ displacement over couplings.

\begin{theorem}\label{modulus}
For $1\le p<\infty$ and $\delta>0$,
\[
 \sup_{W_p(X,Y)\le\delta}d_K(X,Y)
 \asymp\sup_{h>0}\min\{F(h),(\delta/h)^p\}.
\]
The constants may be taken independent of $p$. The right hand side is comparable to $F(h_*)$ at any positive root of $h_*^p F(h_*)=\delta^p$.
\end{theorem}
\begin{proof}
For each $h$ a coupling gives the upper bound $Q_X(h)+(\delta/h)^p$ by splitting at displacement $h$ and taking an infimum. For a lower bound choose a nearly maximizing window $(x,x+h]$. Move mass up to $(\delta/h)^p$ from that window to $x$, splitting an atom if necessary. The resulting jump in the distribution function is that mass. Take the supremum and use Theorem~\ref{main}. The positive continuous function $h^pF(h)$ tends to zero and infinity at the respective endpoints, so a root exists. The upper and lower estimates agree there within absolute constants.
\end{proof}

For fixed coefficients and fixed $p$ the three small-error rates are therefore $\delta^{p/(p+1)}$ for bounded nonzero densities, $\delta^{p/(2p+1)}$ for a single square, and $(\delta\log(1/\delta))^{p/(p+1)}$ for two squares of opposite signs. Formula~\eqref{profile} also permits the coefficients to vary with the approximation error. The companion computes the profile and locates a crossing on a logarithmic scale.

\section{Translation in total variation}

For probability laws let $d_{\rm TV}$ denote the supremum over measurable events. We abbreviate $\omega_X(h)=d_{\rm TV}(X,X+h)$. The fractional smoothness theorem of Bogachev, Kosov and Zelenov \cite{BKZ} gives a general degree-based regularity scale for Gaussian polynomials. In degree two one can resolve the entire transition between bounded variation, the isolated edge and the saddle.

\begin{theorem}\label{translation}
Uniformly over the coefficients above and all $h>0$,
\[
 Q_X(h)\le\omega_X(h)\le C Q_X(h),\qquad
 \sup_{\substack{Z\text{ independent of }X\\ \E |Z|\le h}}
 d_{\rm TV}(X,X+Z)\asymp Q_X(h).
\]
\end{theorem}
The second comparison allows arbitrary independent errors, including rare large changes. Independence is essential. Rounding a continuously distributed $X$ to a fine grid has arbitrarily small displacement but total variation one.

\begin{proof}
Half-lines give the first lower bound. Once the translation estimate holds, average it over the independent noise and use $Q_X(u)\le(1+u/h)Q_X(h)$ by covering. The constant error $Z=h$ gives the reverse comparison.

We prove the upper bound by showing that the estimates for interval probabilities also control translations. We use the mass norm of signed measures, twice $d_{\rm TV}$ for a difference of probabilities. A density with total variation of the function at most $A$ has translation difference of mass norm at most $Ah$, by integrating its distributional derivative.

\emph{One term.} In Lemma~\ref{split} we may instead write the density as the sum of
\[
 v(y)=\frac{w}{\sqrt{2\pi y}}\1_{\{0<y<b\}}
\]
and a signed remainder $g$ of bounded mass norm and function variation $O(1/s)$. Indeed with $z=\sqrt{y/l}$ the factor multiplying $w/\sqrt{2\pi y}$ in the density is $e^{-z^2/2}\cosh(az)$. Up to $z=1/(1+a)$ its difference from one is $O((1+a)^2z^2)$ and its derivative is $O((1+a)^2z)$. After division by $z$ and integration of the derivative of the quotient, the variation is $O(w/\sqrt b)=O(1/s)$ including the cutoff jump. Beyond it the density is $O(1/s)$ and has at most two critical points because $a\tanh(az)=z+1/z$ compares a concave and a strictly convex function. The linear case has variation $O(1/s)$ directly.

\emph{Remainders.} For any sublist sum $U$ of scale $r>0$ as in Lemma~\ref{diffuse},
\[
 \omega_U(h)\lesssim\min(1,\sqrt{h/r}).
\]
If a single scale is at least $r/3$ this follows from the preceding split by integrating the first $h$ units of the decreasing singularity and convolving. Otherwise separate the squares into three groups of total squared scale at least $r^2/5$ each by greedy accumulation. In this case we claim $\omega_U(h)\lesssim h/r$.

First use a finite sublist. For $D=\|\nabla U\|^2$ Gaussian integration gives
\[
 \E e^{-tD}=\prod_i
 \frac{\exp(-t\mu_i^2/(1+8t\lambda_i^2))}{\sqrt{1+8t\lambda_i^2}}
 \le (1+c t r^2)^{-3/2}.
\]
Apply $e^x\ge1+x$ to each squared reciprocal and multiply within the three groups. Thus $\E D^{-1}\lesssim r^{-2}$. For a smooth compactly supported $\varphi$, Gaussian integration by parts against the vector $\nabla U/(D+\epsilon)$ gives
\[
 \left|\E\left[\varphi'(U)D/(D+\epsilon)\right]\right|
 \lesssim \|\varphi\|_\infty
 \left(\E\frac{|G\cdot\nabla U-\Delta U|}{D+\epsilon}
       +r\,\E D^{-1}\right),
\]
where $G$ denotes the Gaussian input and $\Delta$ the Laplacian. To control the first term one needs an inverse moment beyond the first. The Laplace bound gives $\E D^{-4/3}\lesssim r^{-8/3}$ by integrating against $t^{1/3}$. The centered sum $G\cdot\nabla U-\Delta U$ has fourth norm $O(r)$ by independence and Gaussian moments. H\"older and passage to zero therefore give $|\E\varphi'(U)|\lesssim\|\varphi\|_\infty/r$. Integrating the translated test in the shift gives the claimed bound by duality. For an infinite series use finite truncations retaining a fixed fraction of each group's mass and lower semicontinuity of the mass norm.

When $U$ splits into two sublists each of scale at least $r/3$, taking a first difference in each convolution factor bounds the second translation difference by $O(h/r)$ in mass norm. The identity $2\Delta_h=\Delta_{2h}-\Delta_h^2$ for the translation difference operator iterated until $2^jh\ge r$ gives $\omega_U(h)\lesssim(h/r)\log(er/h)$ for $h\le r$. In particular this is $O((h/r)^{3/4})$.

\emph{Combination.} For any interval $I$, the variation of the function $\1_I*\mathcal L(U)$ is $2\omega_U(|I|)$, since its derivative is the difference of two translates. Consequently convolving the singular $v$ with a probability having shift modulus at most $C\min(1,(h/r)^{3/4})$ produces function variation at most $C'w/\sqrt r$. Indeed integrate the interval bound over the superlevel sets of $v$, whose lengths at height $z$ are at most $C w^2/z^2$. The integral splits at $z=w/\sqrt r$. The same conclusion holds for a signed density of bounded mass norm and variation $O(1/r)$ by the same integral with exponent one.

Use the cases of the proof of Theorem~\ref{main}. For $h\ge\tau_1$ the claim follows by the ordinary term. For $s_1\le\tau_2/2$ the three groups constructed there give $O(h/\tau_1)$. Otherwise $s_1\asymp\tau_1$. The first remainder $g_1$ costs $O(h/s_1)$. If $h\ge\tau_2$ translate $v_1$ directly at cost $O(w_1\sqrt h)$. For $h<\tau_2$ and $s_2\le\tau_3$, the two-group estimate and the preceding interval argument give $O(w_1 h/\sqrt{\tau_2})$. If $s_2>\tau_3$, convolving $v_1$ with $g_2$ gives the same bound.

It remains to convolve the two singular terms. For equal signs their convolution on the positive axis is decreasing, bounded by $Cw_1w_2$. Indeed substitute $y=xu$ into the beta integral at $x>0$, after which the cutoff domain shrinks with $x$. This costs $O(h w_1w_2)$. For opposite signs the convolution decreases on each side away from zero, by the integral in the upper estimate for Theorem~\ref{main} with the two cutoffs retained. Its superlevel sets are intervals, of length at most $C s_2 e^{-cz/(w_1w_2)}$ at heights $z>C_0w_1w_2$ by the logarithmic estimate. For low levels the length need not be $O(s_2)$, so integrate levels below $C_0 w_1w_2$ directly at variation cost two per level. For higher levels apply the exponential length estimate and the interval argument with the third remainder, whose shift exponent is $1/2$. For $h\ge\tau_3$ one can instead use the direct mass bound $2\min(h,|I|)$ for shifting an interval indicator. In both cases integration gives
\[
 C h w_1w_2[1+\log_+(s_2/(h+\tau_3))].
\]
The constant term is absorbed by $C w_1h/\sqrt{s_2}$. These are the three contributions to $F(h)$, proving the assertion.
\end{proof}

\section*{Local mass and global variation in Gaussian polynomial images}

The proof of Theorem~\ref{translation} isolates an edge and a saddle.
At higher degree, fractional smoothness estimates such as \cite{BKZ}
give a common scale for the class.  We seek control by the concentration function of the
individual polynomial.
Let $G$ be standard Gaussian in $\R^n$.

\begin{slateconjecture}
For each $d\ge3$ there is a finite $C_d$, independent of $n$, such that
every nonconstant real polynomial $P$ of degree at most $d$ satisfies
\[
 d_{\rm TV}(P(G),P(G)+h)\le C_d Q_{P(G)}(h)
 \qquad(h>0).
\]
\end{slateconjecture}

A polynomial perturbation can move different parts of a law in
different directions.  Kosov's estimate (arXiv:2105.04016) uses a
two-dimensional definite restriction.  To isolate the effect of
degeneracy, consider a homogeneous reference form.

\begin{slatequestion}
For nonzero symmetric $A$ put $X_A=G^tAG-\operatorname{tr}A$.
For every polynomial $R$ of degree at most $d$ with
$\delta=\|R(G)\|_2>0$, is
\[
 d_{\rm TV}(X_A,X_A+R(G))\le C_d Q_{X_A}(\delta)
\]
uniformly in dimension, rank and signature?
\end{slatequestion}

\begin{slatequestion}
Fix $d\ge3$ and $c>0$.  If $\deg P\le d$, $\Var P(G)=1$ and
$Q_{P(G)}(h)\ge c h^{1/d}$, how fast, if at all, must
\[
 \inf_{\|u\|=1,\ a,b,s\in\R}
 \|P(G)-b-a(u^tG-s)^d\|_2
\]
tend to zero with $h$, uniformly in the dimension?  This asks for
an inverse theorem at a single shrinking observation scale.
\end{slatequestion}

\end{document}